\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!60!black,
  pdftitle={A Conjecture on the Permanent of Positive Semidefinite Matrices},pdfauthor={Yair Lavi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\supplementguide}{\href{https://doi.org/10.5281/zenodo.22976216}{supplement guide}\footnote{\url{https://doi.org/10.5281/zenodo.22976216}}}
\title{A Conjecture on the Permanent of Positive Semidefinite Matrices}
\author{Yair Lavi}
\date{26 September 2026}
\begin{document}
\maketitle

\begin{abstract}
We state the following conjecture of the author and prove it
for $n\leq5$. Let $A=(a_{ij})$ be a complex positive semidefinite
$n\times n$ matrix with $n\geq1$, and let $\chi_\lambda$ be an irreducible
character of $S_n$ of degree $d_\lambda$. For $\sigma\in S_n$, put
$a_\sigma=\prod_{i=1}^n a_{i,\sigma(i)}$. The conjecture asserts that
\[
\sum_{\sigma,\tau\in S_n}\chi_\lambda(\sigma\tau)a_\sigma a_\tau
\leq d_\lambda\bigl(\operatorname{per}A\bigr)^2.
\]
We show that Soules' permanent-on-top conjecture implies this inequality,
and that it in turn implies both Lieb's immanant dominance and Chollet's
permanent inequality. We also settle the previously unresolved order-four
case of Soules' conjecture.
\end{abstract}



\section{Introduction}\label{section:1}

Let $S_n$ be the permutations of $[n]=\{1,\ldots,n\}$. For a complex
$n\times n$ matrix $A=(a_{ij})$, put
\[
a_\sigma(A)=\prod_{i=1}^n a_{i,\sigma(i)},\qquad
\operatorname{per}A=\sum_{\sigma\in S_n}a_\sigma(A).
\tag{1.1}\label{eq:1.1}
\]
Throughout the paper, positive semidefinite means Hermitian positive
semidefinite, written $A\succeq0$. For Hermitian matrices of the same order,
$X\preceq Y$ means $Y-X\succeq0$. We write $\lambda\vdash n$ when $\lambda$
is a partition of $n$; it labels an irreducible character $\chi_\lambda$
of $S_n$ with degree $d_\lambda=\chi_\lambda(e)$. Our conjecture is the
following quadratic inequality.

\begin{conjecture}[quadratic permanental dominance]\label{statement:1.1}
For every $n\geq1$,
every $A\succeq0$ of order $n$, and every $\lambda\vdash n$,
\[
\boxed{\displaystyle
\sum_{\sigma,\tau\in S_n}
\chi_\lambda(\sigma\tau)a_\sigma(A)a_\tau(A)
\leq d_\lambda\bigl(\operatorname{per}A\bigr)^2.}
\tag{1.2}\label{eq:1.2}
\]
\end{conjecture}

The sum on the left is real and nonnegative, as Section~\ref{section:2} explains.

Soules proposed a stronger spectral conjecture in his 1966 dissertation
\cite{ref10}; his 1994 paper \cite{ref3} developed the approach. The \textbf{Schur power
matrix} of $A$ is the $n!\times n!$ matrix, indexed by $S_n$, with entries
\[
\Pi(A)_{\sigma,\tau}=\prod_{i=1}^n a_{\sigma(i),\tau(i)}.
\tag{1.3}\label{eq:1.3}
\]
For $A\succeq0$, this matrix is positive semidefinite and has
$\operatorname{per}A$ as an eigenvalue. The \textbf{permanent-on-top conjecture}
is that this is its largest eigenvalue. Bapat and Sunder \cite{ref2} proved it for
$n\leq3$. Shchesnovich \cite{ref4} gave a complex order-five counterexample.
Its direct sum with $I_{n-5}$ for $n>5$ preserves the permanent and embeds
the order-five Schur power matrix as a principal submatrix. Thus the
conjecture fails for every $n\geq5$. The order-four case remained open \cite{ref8}.
We settle it in Theorem~\ref{statement:3.1}.

Lieb's \textbf{permanental-dominance conjecture} \cite{ref1} concerns the immanant
\[
\operatorname{Imm}_\lambda(A)
=\sum_{\sigma\in S_n}\chi_\lambda(\sigma)a_\sigma(A).
\tag{1.4}\label{eq:1.4}
\]
It asserts $\operatorname{Imm}_\lambda(A)\leq
d_\lambda\operatorname{per}A$ for every $A\succeq0$ and $\lambda\vdash n$.

\textbf{Chollet's conjecture} \cite{ref5} concerns the entrywise product
$(A\circ B)_{ij}=a_{ij}b_{ij}$: for two positive semidefinite matrices of the
same order, it asserts
\[
\operatorname{per}(A\circ B)
\leq\operatorname{per}A\,\operatorname{per}B.
\tag{1.5}\label{eq:1.5}
\]
Pate established Lieb's conjecture for all irreducible $S_n$ immanants
through order 13 \cite{ref11}, and a recent preprint of Li claims the same through
order 15 \cite{ref15}. For Chollet's conjecture, Hutchinson proved the real
order-four case \cite{ref12}, Rodtes the complex case \cite{ref13}, and a recent unrefereed
preprint of Li, Zhao, and Luo claims the inequality through order six \cite{ref14}.

Our main result is Theorem~\ref{statement:4.1}: inequality \eqref{eq:1.2} holds for every complex
positive semidefinite matrix through order five and every partition of its
order. For $n\leq4$, this follows from our new order-four Soules theorem,
the known cases through order three, and the implication theorem in the
following section. Theorem~\ref{statement:4.1} also yields alternative proofs of the
order-five cases of Lieb's and Chollet's inequalities. Theorem~\ref{statement:3.1} gives
another proof of Chollet's complex order-four case.

The order-four proof is computer assisted: its finite polynomial identities
and positivity certificates are checked with exact arithmetic. At order five,
two character blocks have short analytic proofs; three further blocks use
exact rational sums of squares. Section~\ref{section:5} identifies the proof data and
replay programs.

\section{The implication theorem}\label{section:2}

\begin{theorem}[implications, at each fixed order]\label{statement:2.1}
For all complex positive
semidefinite matrices of a fixed order $n$,
\[
\begin{gathered}
\text{Soules' permanent-on-top}\\
\text{conjecture}
\end{gathered}
\Longrightarrow \text{Conjecture 1.1}
\Longrightarrow
\begin{cases}
\text{Lieb's immanant inequality},\\
\text{Chollet's inequality}.
\end{cases}
\tag{2.1}\label{eq:2.1}
\]
\end{theorem}

To prove the theorem, choose a unitary irreducible representation
$\rho_\lambda$ with character $\chi_\lambda$ and dimension $d_\lambda$,
and define its Fourier block by
\[
F_\lambda(A)=\sum_{\sigma\in S_n}a_\sigma(A)\rho_\lambda(\sigma).
\tag{2.2}\label{eq:2.2}
\]
The choice of equivalent representation does not affect the eigenvalues.
The trivial block is the scalar $\operatorname{per}A$; the sign block is
$\det A$. We record the positivity and normalization used throughout.

\begin{lemma}\label{statement:2.2}
If $A\succeq0$, then every $F_\lambda(A)$ is Hermitian
positive semidefinite. Moreover,
\[
\operatorname{tr}F_\lambda(A)^2
=\sum_{\sigma,\tau\in S_n}
\chi_\lambda(\sigma\tau)a_\sigma(A)a_\tau(A),
\tag{2.3}\label{eq:2.3}
\]
and the spectrum of $\Pi(A)$ consists of the spectrum of each
$F_\lambda(A)$ repeated $d_\lambda$ times.

\end{lemma}

\begin{proof}
Write $A$ as the Gram matrix of vectors $v_1,\ldots,v_n$.
Equation \eqref{eq:1.3} is the Gram matrix of the tensors
$v_{\sigma(1)}\otimes\cdots\otimes v_{\sigma(n)}$. Reindexing the product
in \eqref{eq:1.3} gives $\Pi(A)_{\sigma,\tau}=a_{\tau\sigma^{-1}}(A)$.
Choose real orthogonal models for the irreducible representations of $S_n$.
The left-regular decomposition gives the unitary similarity
\[
\Pi(A)\simeq\bigoplus_{\lambda\vdash n}
F_\lambda(A^T)\otimes I_{d_\lambda},
\qquad F_\lambda(A^T)=\overline{F_\lambda(A)}.
\]
The second identity uses that $A$ is Hermitian and the representation
matrices are real. Also $a_{\sigma^{-1}}(A)=\overline{a_\sigma(A)}$, so
$F_\lambda(A)$ is Hermitian. It has the same spectrum as its complex
conjugate, a positive semidefinite block of $\Pi(A)$, and is therefore
positive semidefinite. Expanding the square in \eqref{eq:2.2} and taking its trace
proves \eqref{eq:2.3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{statement:2.1}]

\textbf{Soules' permanent-on-top conjecture $\Longrightarrow$ Conjecture~\ref{statement:1.1}.}
Under Soules' conjecture, Lemma~\ref{statement:2.2} puts every
eigenvalue of $F_\lambda(A)$ in $[0,\operatorname{per}A]$. Squaring and
summing gives $\operatorname{tr}F_\lambda(A)^2\leq
d_\lambda(\operatorname{per}A)^2$, which is \eqref{eq:1.2}.

\textbf{Conjecture~\ref{statement:1.1} $\Longrightarrow$ Lieb's immanant inequality.}
Assuming \eqref{eq:1.2}, Cauchy--Schwarz on the eigenvalues gives
\[
\operatorname{Imm}_\lambda(A)=\operatorname{tr}F_\lambda(A)
\leq\sqrt{d_\lambda\operatorname{tr}F_\lambda(A)^2}
\leq d_\lambda\operatorname{per}A.
\tag{2.4}\label{eq:2.4}
\]
\textbf{Conjecture~\ref{statement:1.1} $\Longrightarrow$ Chollet's inequality.}
Assuming \eqref{eq:1.2}, Fourier orthogonality gives the exact identity
\[
n!\operatorname{per}(A\circ\overline A)
=\sum_{\lambda\vdash n}d_\lambda
\operatorname{tr}F_\lambda(A)^2.
\tag{2.5}\label{eq:2.5}
\]
Since $\sum_{\lambda\vdash n}d_\lambda^2=n!$, inequality \eqref{eq:1.2} bounds
the right side by $n!(\operatorname{per}A)^2$. Thus
$\operatorname{per}(A\circ\overline A)\leq(\operatorname{per}A)^2$.
For another positive semidefinite $B$, Cauchy--Schwarz on the vectors
$(a_\sigma(A))_\sigma$ and $(a_\sigma(B))_\sigma$ yields
\[
\operatorname{per}(A\circ B)
\leq\left|\operatorname{per}(A\circ B)\right|
\leq\sqrt{\operatorname{per}(A\circ\overline A)
\operatorname{per}(B\circ\overline B)}
\leq\operatorname{per}A\,\operatorname{per}B.
\tag{2.6}\label{eq:2.6}
\]
This proves Chollet's inequality and completes the theorem.
\end{proof}

\section{Soules' conjecture in order four}\label{section:3}

\begin{theorem}\label{statement:3.1}
If $A\succeq0$ is a complex $4\times4$ matrix, then
$\Pi(A)\preceq(\operatorname{per}A)I_{24}$.

\end{theorem}

\begin{proof}

The proof reduces to five finite, exact characteristic certificates. We
give the reduction and the certificate checks explicitly enough to identify
every mathematical obligation; the full integer data and verifier are listed
in Section~\ref{section:5}.

For $\lambda\vdash4$ put
$\Delta_\lambda=(\operatorname{per}A)I_{d_\lambda}-F_\lambda(A)$.
The trivial block has $\Delta=0$. For the sign block, the classical
permanent diagonal-product inequality \cite{ref6} and Hadamard's determinant
inequality give
$0\leq\det A\leq\prod_i a_{ii}\leq\operatorname{per}A$. For the other three
blocks we use the elementary-symmetric functions $e_k(\Delta)$ of their
eigenvalues. The known order-four cases of Lieb's normalized immanant
inequality \cite{ref7,ref11} give
\[
e_1(\Delta_\lambda)
=d_\lambda\operatorname{per}A-\operatorname{Imm}_\lambda(A)\geq0.
\tag{3.1}\label{eq:3.1}
\]
For a Hermitian $2\times2$ matrix, $e_1,e_2\geq0$ imply positive
semidefiniteness; for a Hermitian $3\times3$ matrix, the same is true of
$e_1,e_2,e_3\geq0$. Indeed, if an eigenvalue were negative, the polynomial
$\det(tI+\Delta)=t^d+e_1t^{d-1}+\cdots+e_d$ would vanish at some $t>0$,
which its nonnegative coefficients forbid. The remaining checks are
therefore these five signs:

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l c p{0.20\linewidth} p{0.43\linewidth}@{}}
\hline
$\lambda$ & $d_\lambda$ & Characteristic signs & Exact certificate \\
\hline
$(2,2)$ & 2 & $e_2\geq0$ & rational matrix sum of squares \\
$(3,1)$ & 3 & $e_2\geq0$, $e_3\geq0$ & rational matrix sum of squares; ten principal minors \\
$(2,1,1)$ & 3 & $e_2\geq0$, $e_3\geq0$ & six parity minors; ten principal minors \\
\hline
\end{tabular}
\end{center}

We next describe the domain on which the certificates are applied.
Positive diagonal congruence scales every Fourier block and
$\operatorname{per}A$ by the same positive factor, so we may work with
correlation matrices. If a
correlation matrix $B$ of order four is singular, then
$\operatorname{rank}B\leq3$ and
$\operatorname{tr}B^2\geq(\operatorname{tr}B)^2/3=16/3$.
Consequently $\sum_{i<j}|b_{ij}|^2\geq2/3$, and some pair has
$|b_{ij}|\geq1/3$. Relabel and apply a diagonal unitary congruence so
that this pair is $(1,2)$ with inner product $\rho\geq1/3$. Generic rank-three frames
admit, after unitary changes and positive rescaling, the triangular chart
\[
v_1=(1,0,0),\quad v_2=(a,1,0),\quad
v_3=(b,c+id,1),\quad v_4=x\in\mathbb C^3,
\qquad a^2=\frac{\rho^2}{1-\rho^2}\geq\frac18,
\tag{3.2}\label{eq:3.2}
\]
with $a,b,c,d$ real. For the $(3,1)$ determinant certificate it is more
convenient to use the equivalent symmetric-pair chart
\[
v_1=(u,1,0),\quad v_2=(u,-1,0),\quad
v_3=(b,c+id,1),\quad v_4=x,\qquad
u^2=\frac{1+\rho}{1-\rho}\geq2.
\tag{3.3}\label{eq:3.3}
\]
In either chart, a phase change of $v_3$, compensated by a unitary change
of the third Gram coordinate, makes $b$ real. Positive scaling of $x$ is
harmless for the homogeneous sign checks, so $x$ needs no normalization.

The sign checks in the table are exact assertions on the respective chart
domains. To state how they are certified, let $z_k(x)$ list the
$\binom{k+2}{2}$ holomorphic monomials of degree $k$ in the three
coordinates of $x$, and let $\mathbf t$ denote the real variables of the
chosen chart. Each $a_\sigma(B)$ has bidegree $(1,1)$ in $x,\bar x$;
the real-valued characteristic expression $e_k(\Delta_\lambda(x))$ is
therefore a Hermitian form of bidegree $(k,k)$. It has a unique Hermitian
coefficient matrix in the $z_k$ basis. For each entry in the table, the
verifier constructs this matrix $C_{\lambda,k}$ and checks the complete
coefficient identity
\[
e_k(\Delta_\lambda(x))
=z_k(x)^*C_{\lambda,k}(\mathbf t)z_k(x).
\tag{3.4}\label{eq:3.4}
\]
The condition $C_{\lambda,k}\succeq0$ is sufficient for the required
nonnegativity.

The two rational matrix sums of squares prove their $6\times6$ matrices
positive semidefinite after multiplication by $1+a^2>0$. The
$(2,1,1)$ quadratic matrix has six exact nonnegative principal minors.
For each determinant matrix, of size $10\times10$, all ten leading
principal minors have exact sign certificates: in the triangular chart the
last sign uses $a^2\geq1/8$, and in the symmetric chart it uses
$u^2\geq2$. The final near-column minor is an exact polynomial of the
form $R(a^2,b^2,c^2,d^2)+abc\,Q(a^2,b^2,c^2,d^2)$; its certificate
proves $R\geq0$ and $R^2-a^2b^2c^2Q^2\geq0$ on the stated domain.
The final standard-hook minor is split exactly into 24 homogeneous layers
in $b^2,c^2,d^2$, with polynomial factorization and rational chart
certificates covering the nonnegative orthant. All factorizations,
coefficient comparisons, rational inequalities, and domain covers are
replayed in integer arithmetic. Each certified leading-minor polynomial
is nonzero and nonnegative on the chart domain, hence positive on a dense
open subset. The finite intersection of these subsets is dense and open,
so Sylvester's criterion applies there; continuity handles the chart
boundaries and nongeneric frames.

It remains to pass from singular to arbitrary correlation matrices. If
$A\neq I$ is positive definite, let $m=\lambda_{\min}(A)$,
$t=1-m$, and $B=(A-mI)/t$. Then $0<t<1$, $B$ is a singular correlation
matrix, and $A=(1-t)I+tB$. Expansion of the diagonal choices gives
\[
\Delta_\lambda(A)=
\sum_{S\subseteq[4]}t^{|S|}(1-t)^{4-|S|}
\left[\operatorname{per}(B[S])I-
\sum_{\sigma\in S_S}a_\sigma(B[S])\rho_\lambda(\sigma)\right],
\tag{3.5}\label{eq:3.5}
\]
where $S_S$ fixes the complement of $S$ and
$\operatorname{per}(B[\varnothing])=1$.
The $S=[4]$ summand is positive semidefinite by the singular certificate.
For a proper $S$, restrict $\rho_\lambda$ to $S_S$; each summand is a
direct sum of blocks of order at most three, where Bapat and Sunder's
theorem \cite{ref2} applies. Every term in \eqref{eq:3.5} is therefore positive
semidefinite. The identity matrix is immediate. Positive diagonal
congruence covers every positive semidefinite matrix with positive diagonal;
continuity covers zero diagonal entries. Lemma~\ref{statement:2.2} now gives
$\Pi(A)\preceq(\operatorname{per}A)I_{24}$, proving Theorem~\ref{statement:3.1}.
\end{proof}

\section{Proof of Conjecture 1.1 through order five}\label{section:4}

\begin{theorem}\label{statement:4.1}
Inequality \eqref{eq:1.2} holds for every $n\leq5$, every complex
positive semidefinite $n\times n$ matrix, and every $\lambda\vdash n$.

\end{theorem}

\begin{proof}
For $n\leq4$ this follows at once from Bapat and Sunder's
theorem \cite{ref2}, Theorem~\ref{statement:3.1}, and the first implication in Theorem~\ref{statement:2.1}. We
therefore treat $n=5$. Positive diagonal congruence reduces matrices with
positive diagonal to correlation matrices, and continuity covers zero
diagonal entries. The trivial block is equality, while for the sign
block $F_{(1^5)}(A)=\det A\leq\operatorname{per}A$. Five nontrivial blocks remain.

We first handle $(4,1)$. For a positive semidefinite $4\times4$
correlation matrix $B$, let
$\operatorname{padj}(B)_{ij}=\operatorname{per}B(i|j)$, where $B(i|j)$
deletes row $i$ and column $j$. The permanental adjugate is positive
semidefinite: it is the Gram matrix of the symmetrized tensors formed by
deleting one Gram vector. We claim
\[
\lambda_{\max}(\operatorname{padj}B)\leq2\operatorname{per}B.
\tag{4.1}\label{eq:4.1}
\]
Indeed, isolate row and column $4$ and write
$B=\left(\begin{smallmatrix}C&c\\c^*&1\end{smallmatrix}\right)$,
$R=\operatorname{padj}(C)^T$, and $q=c^*Rc$.
Then $R\succeq0$, $\operatorname{per}B=\operatorname{per}C+q$, and expansion of the
permanental cofactors along the isolated row shows that its absolute row
sum is $\operatorname{per}C+\|Rc\|_1$. A phase choice puts the three
off-diagonal moduli of $C$ in $a,b,t\in[0,1]$ and its remaining phase at $\theta$; with
$u=a^2+b^2+t^2$ one has
\[
\begin{aligned}
\operatorname{per}C&=1+u+2abt\cos\theta\geq\max(1,2u),\\
\omega^*R\omega&\leq3+2\sqrt{3u}+3u\leq8\operatorname{per}C
\quad(|\omega_j|=1).
\end{aligned}
\tag{4.2}\label{eq:4.2}
\]
Indeed $\operatorname{per}C=\det C+2u\geq2u$, while
$2abt\leq a^2+b^2$ gives $\operatorname{per}C\geq1$.
If $u\leq1/2$, the middle expression in \eqref{eq:4.2} is at most
$9/2+\sqrt6<8$; if $u\geq1/2$, its difference from $16u$ is
$13u-2\sqrt{3u}-3\geq7/2-\sqrt6>0$. This proves the last bound
in \eqref{eq:4.2}. Duality of $\ell^1$ and $\ell^\infty$,
followed by Cauchy--Schwarz in the $R$-seminorm, yields
$\|Rc\|_1\leq\sqrt{8(\operatorname{per}C)q}
\leq\operatorname{per}C+2q$. Thus every absolute row sum of
$\operatorname{padj}B$ is at most $2\operatorname{per}B$, proving \eqref{eq:4.1}.

Now let $A$ be a $5\times5$ correlation matrix and set
$\Gamma_{ij}=a_{ij}\operatorname{per}A(i|j)$. The natural permutation
representation is the sum of the trivial and $(4,1)$ representations;
its Fourier matrix is $\Gamma$ up to transpose. Hence
\[
\|\Gamma\|_F^2=(\operatorname{per}A)^2+
\operatorname{tr}F_{(4,1)}(A)^2.
\tag{4.3}\label{eq:4.3}
\]
For any chosen row, write
$A=\left(\begin{smallmatrix}B&c\\c^*&1\end{smallmatrix}\right)$
after relabeling, with $R=\operatorname{padj}(B)^T$ and $q=c^*Rc$,
so $\operatorname{per}A=\operatorname{per}B+q$.
Because $|c_j|\leq1$, \eqref{eq:4.1} gives
\[
\sum_{j\ne5}|\Gamma_{5j}|^2
\leq c^*R^2c\leq2(\operatorname{per}B)q,
\qquad |\Gamma_{55}|^2=(\operatorname{per}B)^2.
\tag{4.4}\label{eq:4.4}
\]
Each of the five rows has squared norm at most
$(\operatorname{per}B+q)^2=(\operatorname{per}A)^2$.
Equations \eqref{eq:4.3} and \eqref{eq:4.4} give
$\operatorname{tr}F_{(4,1)}(A)^2\leq4(\operatorname{per}A)^2$.

For $(2,1,1,1)$, consider first a singular $5\times5$ correlation
matrix $B$. The sign-twisted natural representation has Fourier matrix
$K_{ij}=(-1)^{i+j}b_{ij}\det B(i|j)$, up to transpose, and decomposes
as the sign representation plus $(2,1,1,1)$. If
$\operatorname{rank}B\leq3$, all fourth-order cofactors vanish and the
desired block is zero. If $\operatorname{rank}B=4$, then $\det B=0$ and
\[
\operatorname{tr}F_{(2,1,1,1)}(B)
=\operatorname{tr}K=e_4(\operatorname{spec}B)
\leq(5/4)^4.
\tag{4.5}\label{eq:4.5}
\]
The last inequality is AM--GM on the four positive eigenvalues, whose
sum is five. Grone and Pierce's correlation inequality \cite{ref9} gives
$\operatorname{per}B\geq\|B\|_F^2/5\geq5/4$ on this singular boundary. For a
positive semidefinite $4\times4$ block, its Frobenius norm is at most
its trace, so \eqref{eq:4.5} implies
\[
\frac{\sqrt{\operatorname{tr}F_{(2,1,1,1)}(B)^2/4}}{\operatorname{per}B}
\leq\frac{(5/4)^4}{2(5/4)}=\frac{125}{128}<1.
\tag{4.6}\label{eq:4.6}
\]
For a nonsingular correlation matrix use the order-five analogue of
\eqref{eq:3.5}: $A=(1-t)I+tB$, with weights $t^{|S|}(1-t)^{5-|S|}$ over
$S\subseteq[5]$. In every proper-subset term, Young restriction yields
blocks of order at most four. Bapat and Sunder \cite{ref2} bound those of order
at most three in operator norm by their permanents, and Theorem~\ref{statement:3.1}
bounds those of order four.

Consequently the full $4\times4$ restricted Fourier matrix
$X_S=\sum_{\sigma\in S_S}a_\sigma(B[S])\rho_{(2,1,1,1)}(\sigma)$ satisfies
$\|X_S\|_F\leq2\operatorname{per}(B[S])$.
The full-set term obeys \eqref{eq:4.6}, and the same weighted subset expansion
holds for $\operatorname{per}A$. The triangle inequality for normalized
Frobenius norm now gives
$\sqrt{\operatorname{tr}F_{(2,1,1,1)}(A)^2/4}\leq
\operatorname{per}A$.
The singular correlation case was treated above, so this covers all $A$.

The remaining three partitions are $(3,2)$, $(3,1,1)$, and $(2,2,1)$,
of dimensions $5,6,5$. For each of them put
\[
R_\lambda(A)=d_\lambda(\operatorname{per}A)^2-
\operatorname{tr}F_\lambda(A)^2
=\sum_{\sigma,\tau\in S_5}
\bigl(d_\lambda-\chi_\lambda(\sigma\tau)\bigr)
a_\sigma(A)a_\tau(A).
\tag{4.7}\label{eq:4.7}
\]
The exact certificates supplied with this paper have the following form:
\[
R_\lambda(A)=\frac1{D_\lambda}
\sum_{b=1}^{38}\mathcal R\!\left(
\prod_{S\in\mathcal B_b}\det A[S]\;
z_b(A)^*Q_bz_b(A)\right).
\tag{4.8}\label{eq:4.8}
\]
Here $D_\lambda$ is a positive integer, $\mathcal B_b$ is an explicit
list of principal index sets, $z_b$ is an explicit vector of monomials
in Gram entries, $Q_b$ is a symmetric integer matrix, and $\mathcal R$
averages simultaneous relabeling by $S_5$ and entrywise conjugation.
Every determinant in \eqref{eq:4.8} is nonnegative on $A\succeq0$. Every $Q_b$
is positive definite: the certificate gives an integer congruence whose
image has positive diagonal and is strictly diagonally dominant, hence
positive definite. This forces the congruence matrix to be invertible
and therefore $Q_b\succ0$. Its verifier checks these integer margins
and the complete coefficient
identity \eqref{eq:4.8}. There are 6,210 balanced degree-ten monomials, grouped
into 82 relabeling/conjugation orbits; explicit averaging makes equality
of the 82 exact orbit coefficients equality of all 6,210 coefficients.
The exact denominators are

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l r r@{}}
\hline
$\lambda$ & $D_\lambda$ & Positive matrices \\
\hline
$(3,2)$ & $28022233339265024$ & 38 \\
$(3,1,1)$ & $28022233339265024$ & 38 \\
$(2,2,1)$ & $14011116669632512$ & 38 \\
\hline
\end{tabular}
\end{center}

Thus \eqref{eq:4.8} proves $R_\lambda(A)\geq0$ for all three remaining blocks,
including singular matrices. All seven partitions of five have now been
covered, and Theorem~\ref{statement:4.1} follows.
\end{proof}

\section{Supplementary material}\label{section:5}

The \supplementguide{} identifies the exact
certificates, full order-four input tree, replay programs, completed
receipt, and SHA-256 digests. All paths below are relative to the
supplement root. For order four, \path{code/audit_pstar_program_soules.py} reconstructs
the five characteristic matrices from the Gram charts, checks the
character identities on complete degree-controlled grids, verifies both
rational matrix sums of squares and all characteristic minors by exact
polynomial division, then checks every final sign certificate. Its
six-component completion receipt is \path{reports/soules/summary.json}.
The order-five function \path{code/certify_n5_p2_minor_sos.py:verify}
checks \eqref{eq:4.8} independently for each of the three supplied gzip JSON
certificates. Numerical optimization was used to find candidates, but no
floating-point acceptance step enters either proof.

\section{Acknowledgments}\label{section:6}

The author formulated Conjecture~\ref{statement:1.1} and proved the implications in Theorem~\ref{statement:2.1}
in 2021, communicating these results privately. The remaining proofs in this
paper were carried out by GPT-5.6-sol, GPT-6 Astra, and Claude Fable 5,
under the guidance of the author. The author has reviewed the resulting proof
arguments.
Responsibility for the final text rests with the author.


\begin{thebibliography}{15}
\small
\raggedright

\bibitem{ref1}
E. H. Lieb, ``Proofs of Some Conjectures on Permanents,'' \emph{Journal of
   Mathematics and Mechanics} \textbf{16} (1966), 127--134.
   \href{https://doi.org/10.1512/iumj.1967.16.16008}{doi:10.1512/iumj.1967.16.16008}.

\bibitem{ref2}
R. B. Bapat and V. S. Sunder, ``An Extremal Property of the Permanent and
   the Determinant,'' \emph{Linear Algebra and its Applications} \textbf{76} (1986),
   153--163.
   \href{https://doi.org/10.1016/0024-3795(86)90220-X}{doi:10.1016/0024-3795(86)90220-X}.

\bibitem{ref3}
G. W. Soules, ``An Approach to the Permanental-Dominance Conjecture,''
   \emph{Linear Algebra and its Applications} \textbf{201} (1994), 211--229.
   \href{https://doi.org/10.1016/0024-3795(94)90117-1}{doi:10.1016/0024-3795(94)90117-1}.

\bibitem{ref4}
V. S. Shchesnovich, ``The Permanent-on-Top Conjecture Is False,''
   \emph{Linear Algebra and its Applications} \textbf{490} (2016), 196--201.
   \href{https://doi.org/10.1016/j.laa.2015.10.034}{doi:10.1016/j.laa.2015.10.034}.

\bibitem{ref5}
J. Chollet, ``Is There a Permanental Analogue to Oppenheim's Inequality?,''
   \emph{American Mathematical Monthly} \textbf{89} (1982), 57--58.
   \href{https://doi.org/10.1080/00029890.1982.11995380}{doi:10.1080/00029890.1982.11995380}.

\bibitem{ref6}
M. Marcus, ``The Permanent Analogue of the Hadamard Determinant Theorem,''
   \emph{Bulletin of the American Mathematical Society} \textbf{69} (1963), 494--496.
   \href{https://doi.org/10.1090/S0002-9904-1963-10975-1}{doi:10.1090/S0002-9904-1963-10975-1}.

\bibitem{ref7}
T. H. Pate, ``Immanant Inequalities and Partition Node Diagrams,''
   \emph{Journal of the London Mathematical Society} \textbf{(2) 46} (1992), 65--80.
   \href{https://doi.org/10.1112/jlms/s2-46.1.65}{doi:10.1112/jlms/s2-46.1.65}.

\bibitem{ref8}
I. M. Wanless, ``Lieb's Permanental Dominance Conjecture,'' in
   \emph{The Physics and Mathematics of Elliott Lieb}, vol. 2, R. L. Frank,
   A. Laptev, M. Lewin, and R. Seiringer, eds., EMS Press, Berlin, 2022,
   501--516. \href{https://doi.org/10.4171/90-2/48}{doi:10.4171/90-2/48}.

\bibitem{ref9}
R. Grone and S. Pierce, ``Permanental Inequalities for Correlation
   Matrices,'' \emph{SIAM Journal on Matrix Analysis and Applications} \textbf{9}
   (1988), 194--201.
   \href{https://doi.org/10.1137/0609016}{doi:10.1137/0609016}.

\bibitem{ref10}
G. W. Soules, \emph{Matrix Functions and the Laplace Expansion Theorem},
    Ph.D. dissertation, University of California, Santa Barbara, 1966.

\bibitem{ref11}
T. H. Pate, ``Row Appending Maps, $\Psi$-Functions, and Immanant
    Inequalities for Hermitian Positive Semi-Definite Matrices,''
    \emph{Proceedings of the London Mathematical Society} \textbf{(3) 76} (1998),
    307--358.
    \href{https://doi.org/10.1112/S0024611598000100}{doi:10.1112/S0024611598000100}.

\bibitem{ref12}
G. Hutchinson, ``An Elementary Proof of Chollet's Permanent Conjecture
    for $4\times4$ Real Matrices,'' \emph{Special Matrices} \textbf{9} (2021), 83--102.
    \href{https://doi.org/10.1515/spma-2020-0126}{doi:10.1515/spma-2020-0126}.

\bibitem{ref13}
K. Rodtes, ``Chollet's Permanent Conjecture for $4\times4$ Matrices,''
    \emph{Linear and Multilinear Algebra} \textbf{72} (2024), no. 16, 2633--2638.
    \href{https://doi.org/10.1080/03081087.2023.2279150}{doi:10.1080/03081087.2023.2279150}.

\bibitem{ref14}
Q. Li, Q. Zhao, and W. Luo, ``Chollet's Permanent Conjecture Through
    Order Six via Border Induction,'' \emph{Preprints.org} 202608.2196/v1
    (31 August 2026), unrefereed preprint.
    \href{https://doi.org/10.20944/preprints202608.2196.v1}{doi:10.20944/preprints202608.2196.v1}.

\bibitem{ref15}
Y. Li, ``Lieb's Permanental Dominance Conjecture for Ordinary Immanants
    through Order Fifteen,'' arXiv:2609.13412 (2026), preprint.
    \href{https://arxiv.org/abs/2609.13412}{arXiv:2609.13412}.
\end{thebibliography}
\end{document}